\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}

\usepackage{microtype,xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Thermodynamic identification from scalar noise under diagonal drift control},pdfauthor={Mark Gladden},pdfsubject={Exact identification and finite acquisition in controlled Ornstein--Uhlenbeck systems}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\adj}{adj}

\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\KL}{KL}
\DeclareMathOperator{\asinh}{asinh}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\invT}{^{-\mathsf T}}
\title{Thermodynamic identification from scalar noise\\under diagonal drift control}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{5 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
A stationary scalar Gaussian record can conceal dissipation in hidden coordinates. We study whether calibrated diagonal drift controls make total entropy production identifiable from one observed coordinate. For an irreducible accretive Ornstein--Uhlenbeck model of known dimension, with all-even time reversal and fixed positive-definite diffusion, the controlled scalar spectra determine baseline stationary entropy production even when the diffusion is numerically unknown. Common loading exposes a holomorphic resolvent norm, and diagonal offsets remove exceptional unobservability. A cancellation-safe reconstruction uses $O(n^4)$ exact scalar spectral queries in expectation, with exact equality and rank tests. Finite acquisition has different limits: explicit entropy-separated pairs require $\Omega(\epsilon^{-4})$ raw linear measurements across a weak link, or exponentially many with hidden distance, uniformly over nonnegative static pins. A specified noisy causal receiver yields bounds on duration after receiver reset and on duration plus stationary starts otherwise. These lower bounds do not supply a finite-record reconstruction method. Selected finite-algebra steps are checked in Lean; the physical spectral, stochastic and acquisition arguments remain analytical.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize One scalar readout is combined with distributed calibrated actuation. Exact queries, finite measurements, and noisy duration are distinct resources.\end{center}
\vspace{0.6em}]

\section{Introduction}\label{sec:intro}
A scalar stationary Gaussian process is time reversible even when its hidden source dissipates. Lucente et al.~\cite{lucente_etal} establish this obstruction and show how observations across physically understood parameter changes can recover thermodynamic information. Their two-dimensional Brownian-gyrator protocol infers entropy production from two scalar correlation measurements, assuming that only one bath temperature changes (Section~IV.A, Eqs.~9--11). We ask what can be learned under a different intervention: independently increasing the physical drift diagonals while holding diffusion fixed. Can the resulting scalar spectra determine total baseline entropy production when the diffusion is not numerically known?

Under the model assumptions in Section~\ref{sec:model}, the answer is affirmative. Common drift loading adds a real direction to the usual imaginary-frequency line. The resulting surface gives the squared norm of a holomorphic resolvent row, whose mixed coefficients determine a Gram realization and its diffusion metric. Independent diagonal offsets make this realization observable for each fixed irreducible drift outside an algebraic exceptional set. Analytic continuation then recovers the baseline entropy, including at an unobservable baseline.

The bivariate kernel is established in linear-quadratic-output (LQO) theory: it appears in Gosea and Antoulas~\cite{gosea_antoulas_2019} (Eq.~32) and in the data-driven interpolation framework of Gosea and Gugercin~\cite{gosea_gugercin} (Lemma~1, Eq.~5, and Theorem~1). Catlin and D'Angelo~\cite{catlin_dangelo} use the classical equal-norm holomorphic-map fact in their stabilization proof (p.~7, citing earlier work). Al Ahmadieh's fixed-matrix determinant irreducibility lemma~\cite{al_ahmadieh} supplies the exceptional-offset argument. Here these ingredients establish an entropy invariant for the specified physical control experiment, together with a cancellation-safe exact-query protocol.

Identification and acquisition require separate analysis. Near-unobservability and poor conditioning already produce statistical hardness in linear systems~\cite{bakshi_etal,tsiamis_pappas}. Our lower-bound examples are fully excited and uniformly stable, have separated entropies, and remain difficult to distinguish under every nonnegative static diagonal loading. Relative spectral bounds and established Gaussian testing methods~\cite{bakshi_etal,kaufmann_etal,hasegawa} give raw-measurement lower bounds. A separate noisy-receiver model gives duration bounds that account for observed stationary initialization, building on Gaussian covariance methods including those of Pasemann and Rei\ss~\cite{pasemann_reiss}.

One observed coordinate is therefore paired with distributed calibrated actuation. Section~\ref{sec:model} defines the three information models. Sections~\ref{sec:exact} and~\ref{sec:finite} establish exact identification and reconstruction; Sections~\ref{sec:barriers} and~\ref{sec:receiver} examine finite acquisition. Section~\ref{sec:related} compares observation and intervention assumptions, and Section~\ref{sec:verification} states the formal and computational limits.

\section{Model and experiments}\label{sec:model}
Let $x_t\in\R^n$ solve
\begin{equation}\label{eq:ou}
 dx_t=-Kx_t\,dt+\sqrt{2D}\,dW_t,
 \qquad D=D\T\succ0.
\end{equation}
The dimension $n$ is known. Every coordinate has even time-reversal parity. The real drift $K$ is irreducible in the directed-matrix sense and accretive: $(K+K\T)/2\succ0$. Irreducibility means that no simultaneous row-column permutation makes $K$ block triangular; weak undirected connectedness is insufficient. The physical control is
\begin{equation}\label{eq:control}
 K_\kappa=K+\diag\kappa,\qquad \kappa\in[0,\infty)^n,
\end{equation}
with $D$ fixed within each model. Different candidate models may have different fixed $D$. The controls, time calibration and observed coordinate $e_0\T x$ are shared and known. Unknown diffusion does not relax these calibration assumptions.

Write $G_\kappa(\omega)=(K_\kappa+i\omega I)^{-1}$. Our full two-sided power spectral density (PSD) convention is
\begin{equation}\label{eq:psd}
 S_\kappa(\omega)=2e_0\T G_\kappa(\omega)D G_\kappa(\omega)^*e_0,
 \qquad f_\kappa=S_\kappa/2.
\end{equation}
Covariances use the inverse Fourier factor $(2\pi)^{-1}$. The baseline covariance $C$ is the unique solution of $KC+CK\T=2D$. The target is the established all-even entropy production~\cite{godreche_luck,landi_etal}
\begin{equation}\label{eq:entropy}
 \sigma(K,D)=\tr\big[(K-DC^{-1})\T D^{-1}(K-DC^{-1})C\big].
\end{equation}
It concerns the uncontrolled stationary system. It excludes loaded-system entropy, switching work, stationary preparation and detector dissipation. A measured-port fluctuation-response relation~\cite{harada_sasa} concerns a different observational quantity; identifying it with total hidden entropy requires additional assumptions.

We distinguish three experiments throughout.
\begin{enumerate}
\item \emph{Exact spectral oracle.} A query returns one exact value of~\eqref{eq:psd} at selected static $\kappa$ and $\omega$. Its count $Q_{\rm ex}$ is neither a bit count nor a finite-trajectory sample count.
\item \emph{Finite raw linear observations.} Each round selects static pins and a finite vector of real linear observations of a fresh independent stationary root path. Timing and filters are fixed before that round. Point evaluations and finite-variance deterministic linear functionals are included. The count $N$ charges the underlying raw scalar observations, even if dependent. A common detector channel may subsequently degrade them.
\item \emph{Entire noisy receiver records.} Each round observes a complete continuous path of the receiver in Section~\ref{sec:receiver}. The resources are recorded duration $\tau$ and, where needed, the number of stationary starts $J$.
\end{enumerate}
In the last two experiments, designs and stopping may depend on \emph{completed} fresh records. Within-record feedback, adaptive sampling or stopping is not allowed. Fresh independent stationary latent preparation is granted; resetting only a receiver does not supply it. There is no universal conversion between $Q_{\rm ex}$, $N$ and $\tau$.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{fig01_scalar_control.pdf}
\caption{One scalar readout with distributed calibrated control. Only coordinate $0$ is observed; the loading acts on every coordinate while diffusion remains fixed. A spatial pattern $tB$ and common loading $uI$ supply two control amplitudes. The displayed coordinates do not specify a coupling topology.}\label{fig:controls}
\end{figure}

\section{Exact noise-only completeness}\label{sec:exact}
\begin{theorem}[Thermodynamic completeness]\label{thm:complete}
Consider two models satisfying Section~\ref{sec:model} with the same dimension and calibrated controls. If their scalar stationary noise spectra agree for $\kappa$ in a nonempty open subset of the positive orthant and $\omega$ in a nonempty open real interval, then
\begin{equation}\label{eq:complete}
 \sigma(K,D)=\sigma(\widetilde K,\widetilde D).
\end{equation}
No susceptibility data or numerical value of either fixed diffusion is required.
\end{theorem}
The theorem identifies a thermodynamic invariant. It does not classify all labeled drift fibers or produce a single control-commuting coordinate transformation between models.

\subsection{An observable common-loading surface}
At any fixed offset, factor $D=LL\T$, put $A=L^{-1}KL$, and set $c\T=e_0\T L$. Common physical loading gives
\begin{equation}\label{eq:norm}
 f(u,\omega)=\norm{c\T(A+zI)^{-1}}^2,
 \qquad z=u+i\omega.
\end{equation}
This is data on an open complex region, rather than one frequency line. A physical loading changes the stationary experiment; exponential weighting of an old record does not implement it.

For a real regular $z_0$, let $B_0=(A+z_0I)^{-1}$ and $v_i=c\T B_0^{i+1}$. The holomorphic row has expansion $\sum_{i\ge0}(-1)^iv_i(z-z_0)^i$. Therefore the surface determines
\begin{equation}\label{eq:gram}
 g_{ij}=v_i v_j\T
 =\frac{(-1)^{i+j}}{i!j!}\partial_z^i\partial_{\bar z}^j f(z_0).
\end{equation}
If $(e_0\T,K)$ is observable, the matrix $V$ with rows $v_0,\ldots,v_{n-1}$ is invertible. Define
\begin{equation}\label{eq:recover}
\begin{aligned}
 M_0&=(g_{ij})_{i,j<n}=VV\T,\\
 M_1&=(g_{i+1,j})_{i,j<n}=VB_0V\T.
\end{aligned}
\end{equation}
With $M_0=RR\T$, write $V=RQ$ for an orthogonal $Q$. Then
\begin{equation}\label{eq:arec}
 \widehat A=(R^{-1}M_1R\invT)^{-1}-z_0I=QAQ\T.
\end{equation}
The block $M_1$ is generally nonsymmetric and must not be symmetrized. Total mixed derivative order $2n-1$ suffices. Equality of the surface forces the same full-rank $M_0$ for a competitor, so the competitor's observability follows from the data.

The covariance and~\eqref{eq:entropy} transform by congruence under invertible coordinates. Hence the whitened orthogonal realization preserves entropy. Equal-norm rigidity is classical; Catlin and D'Angelo~\cite{catlin_dangelo} use it in their stabilization proof (p.~7). The finite Gram construction here specifies the information exposed by the physical controls. Equivalently,~\eqref{eq:norm} is the conjugate diagonal of the LQO bivariate kernel
\begin{equation}\label{eq:lqo}
 H_2(z,w)=e_0\T(zI+K)^{-1}D(wI+K\T)^{-1}e_0,
\end{equation}
with LQO state matrix $-K\T$, input $e_0$ and quadratic output matrix $D$~\cite{gosea_antoulas_2019,gosea_gugercin}.

\subsection{Removing exceptional unobservability}
For fixed irreducible $K$, Al Ahmadieh's Lemma~5.1~\cite{al_ahmadieh} states that $\det(K+\diag x)$ is irreducible. After adjoining $s$ and substituting $x_i=\kappa_i+s$, the monic characteristic polynomial is coprime, over $\R(\kappa)$, to the root principal cofactor of smaller $s$-degree. Their resultant is nonzero. Thus observable offsets occur off a proper algebraic set, even for sparse fixed off-diagonal coefficients or rank-one cuts.

Near such a positive offset, small common shifts remain allowed. The preceding Gram argument identifies the loaded entropy there. Both entropy functions are real analytic on a connected stable neighborhood containing the nonnegative orthant and baseline. Equality on an open set extends to $\kappa=0$, proving Theorem~\ref{thm:complete}. Appendix~\ref{app:exact} gives the resultant and continuation details.

\begin{corollary}[Modelwise two-amplitude sufficiency]\label{cor:pattern}
For each fixed true irreducible $K$, Lebesgue-almost every positive diagonal pattern $B$ makes $K+tB$ observable except at finitely many $t$. The noise surface under $K+tB+uI$ then determines baseline entropy against every matching same-dimensional competitor.
\end{corollary}
Any law absolutely continuous with respect to Lebesgue measure on the positive orthant therefore succeeds almost surely for each fixed $K$. A non-atomic law alone is insufficient. This does not select one pattern for all $K$. The two amplitudes still actuate all coordinates. Pairwise distinct slopes alone are not a universal certificate.

\subsection{A connected common-loading dark pair}\label{sec:dark}
A four-state star with diagonal $3$ and reciprocal root edges $-1/4$ has a two-dimensional hidden subspace orthogonal to $(1,1,1)$. Adding a hidden skew rotation of frequency $\sqrt3/2$ leaves the entire root resolvent row unchanged under common shifts, while changing entropy from $0$ to $1/2$. Both drifts are irreducible and accretive. Thus irreducibility does not imply baseline observability. The pattern $B=\diag(1,2,3,5)$ reveals this particular rotation, but is not universally sufficient. Appendix~\ref{app:dark} supplies the matrices and exact identities.

\label{claim:response}Response alone has a different ambiguity: diagonal similarity fixing the root preserves scalar susceptibility under every diagonal loading, while entropy can change if physical $D$ is held fixed. The noise-only theorem shows that response is not indispensable once the complete calibrated noise family is available.

\section{A finite exact-query protocol}\label{sec:finite}
The continuum theorem admits a finite, checked construction. This exact-arithmetic protocol includes exact equality and rank tests. Its query bound is not an arithmetic-running-time bound, an optimality result, or a finite-record guarantee.

\begin{theorem}[Cancellation-safe exact reconstruction]\label{thm:queries}
Under the model assumptions of Section~\ref{sec:model}, for $n\ge2$, let
\begin{equation}\label{eq:counts}
 d=\frac{n(n-1)}2,\quad r=\frac{(n-1)(n-2)}2,\quad M_n=2n(4n-1).
\end{equation}
Fix $b_0=1$ and independently draw hidden $b_i$ uniformly from $\{1,\ldots,q\}$ with $q\ge\max(1,2r)$. Put $B=\diag b$. In the full fixed-diffusion class let $k_*=d+2$. In a class requiring $BD=DB$ for every admitted competitor and every sampled pattern, let $k_*=d$.

A protocol using at most $M_n(r+k_*)$ exact half-PSD values per draw either rejects that pattern or returns the correct baseline entropy. It succeeds after at most two draws in expectation for each fixed true $K$. For $n=1$, entropy is identically zero and no query is needed.
\end{theorem}
The shorter count requires a class restriction, not merely accidental commutation of the true diffusion. A diagonal-diffusion class is one example where this restriction holds for every sampled diagonal pattern.

\subsection{Finite grids and a data rank certificate}\label{sec:rank}
At one offset $t$, let $p(z)=\det(zI+K+tB)$ and $r_0(z)=e_0\T\adj(zI+K+tB)$. Stack its row coefficients into $R_0$ and put $H=R_0DR_0\T$. The surface is
\begin{equation}\label{eq:rational}
 F(z,w)=\frac{r_0(z)D r_0(w)\T}{p(z)p(w)}.
\end{equation}
Use symmetric bivariate monomials for numerator indices $0\le i\le j<n$ and denominator indices $0\le i\le j\le n$, fixing the $(n,n)$ coefficient to one. There are $n^2+2n$ unknown coefficients. On $z=u+i\sqrt v$, $w=u-i\sqrt v$, these are real polynomials in $(u,v)$.

The Cartesian grid of $4n-1$ distinct nonnegative $u$ and $2n$ distinct nonnegative $v$ determines the rational surface. Cross-multiplication gives degree at most $4n-2$ in $u$ and $2n-1$ in $v$; successive root counts force identity. Accretivity prevents poles on the grid.

The normalized linear coefficient fit has full column rank exactly at observable $n$-state offsets. Positive $H$ makes the numerator coprime with $p(z)p(w)$, including repeated roots. An unobservable surface admits distinct monic padding factors and therefore a deficient fit. Exact rank, not a floating threshold, is the certificate. The recovered denominator gives $p(z)=z^n+\sum_{i<n}a_iz^i$; coefficient comparison yields
\begin{equation}\label{eq:companion}
 T_{i,n-1}=a_i,\quad T_{i,i-1}=-1\ (i\ge1),\quad
 R_0(K+tB)=TR_0,
\end{equation}
with other entries zero. The recovered $(T,H)$ has the same entropy as $(K+tB,D)$. Appendix~\ref{app:grid} proves the rank statement. This is a specific exact-grid use of established bivariate realization methods~\cite{gosea_antoulas_2019,gosea_gugercin}.

\subsection{Returning without rational cancellation}\label{sec:return}
On skew matrices define $\mathcal W(K)X=KX+XK\T$, a representation of the classical second additive compound~\cite{banaji}. Set
\begin{equation}\label{eq:qh}
 q(t)=\det\mathcal W(K+tB),\qquad
 h(t)=q(t)\sigma(K+tB,D).
\end{equation}
Then $\deg q=d$ with known leading coefficient
\begin{equation}\label{eq:qlead}
 q_d=\prod_{i<j}(b_i+b_j)>0.
\end{equation}
The circulation $J=KC-D$ obeys
\begin{equation}\label{eq:circulation}
 KJ+JK\T=KD-DK\T,\qquad
 \sigma=\tr(K\T D^{-1}J).
\end{equation}
The adjugate formula gives $\deg h\le d+1$ generally and $\deg h\le d-1$ if $BD=DB$. Congruence $X\mapsto R_0XR_0\T$ intertwines $\mathcal W(K+tB)$ with $\mathcal W(T)$, so $q(t)$ is available from each reconstructed drift without aligning gauges across offsets.

Interpolate $q-q_dt^d$ and $h$ separately from $k_*$ accepted offsets, then return $h(0)/q(0)$. Positive stability gives $q(0)>0$. Zero entropy, lower numerator degree and common factors cause no singularity in this polynomial return. Fitting only a reduced rational entropy curve would lose the additional known denominator information.

\subsection{Inputs and termination}
The algorithm receives only $n$, the calibrated controls, the admitted diffusion class and the queried values. It does not receive the physical $K$ or numerical $D$.
\begin{enumerate}
\item Draw $B$, choose $r+k_*$ distinct positive offsets, and query the $M_n$-point grid at each until $k_*$ exact fits pass.
\item Reject rank-deficient fits. From accepted fits extract $T,H$, solve the covariance equation, and compute $q(t),h(t)$.
\item If fewer than $k_*$ fits pass, redraw. Otherwise interpolate the two polynomials and return the baseline ratio.
\end{enumerate}
The observability determinant is independent of the root loading and has degree at most $r$ in all diagonal controls. A root bound gives a good pattern with probability at least $1/2$, and a good ray has at most $r$ exceptional offsets. Every successful return is correct, including successes outside that sufficient event. Appendix~\ref{app:counts} supplies the proof.

For the four-state dark example in the commuting class, six accepted grids use $720$ exact values; the worst-case per-draw budget is $1080$. A three-state full-diffusion example uses five accepted grids, $330$ values, with a per-draw budget of $396$. These counts do not include a guarantee for acquiring any value to finite precision. Supplied spectral-error bounds can be propagated conditionally (Appendix~\ref{app:interval}), but their acquisition is not established.

\section{Finite-measurement barriers}\label{sec:barriers}
\begin{proposition}[Relative spectra and finite records]\label{prop:finitekl}
Suppose two centered stationary scalar Gaussian models obey $R^{-1}\le S_1/S_0\le R$ for every frequency and every admitted static pin, with $R>1$. For any predetermined vector of $q$ raw real linear observations, both Gaussian KL directions are at most
\begin{equation}\label{eq:finitekl}
 \frac q2\phi(R),\qquad \phi(R)=R-1-\log R.
\end{equation}
For an almost-surely stopping fresh-record protocol with both testing errors at most $a$, where $0<a<1/2$, either model requires
\begin{equation}\label{eq:countlb}
 \E_jN\ge\frac{2L_a}{\phi(R)},\qquad
 L_a=(1-2a)\log\frac{1-a}{a}.
\end{equation}
The same applies to entropy accuracy strictly below half the gap. For $R=1$, discrimination is impossible.
\end{proposition}
Spectral integration gives a Loewner covariance sandwich. Singular covariance matrices share a nullspace and are restricted to their common support; repeated observations do not invalidate the statement. Gaussian KL, common-channel data processing and the conditional fresh-record chain rule prove the bound. Appendix~\ref{app:stat} includes the stopping limit. Bakshi et al.~\cite{bakshi_etal} (Lemmas~9.8--9.9, Theorem~9.11) directly precede the covariance-comparison method; Kaufmann et al.~\cite{kaufmann_etal} precede the stopped change-of-measure step.

\subsection{A weak link in three dimensions}
\begin{theorem}[Weak-link acquisition]\label{thm:weak}
For $0<\epsilon\le1/2$, $D=I$ and $j\in\{0,1\}$, let
\begin{equation}\label{eq:weak}
 K_j=\begin{pmatrix}
 3&-\epsilon&0\\-\epsilon&3&-1/2+j\\0&-1/2-j&3
 \end{pmatrix}.
\end{equation}
Both models are irreducible, have symmetric part greater than $2I$, and are observable under every diagonal loading. Their baseline entropies are
\begin{equation}\label{eq:weakentropy}
 \sigma_0=0,\qquad \sigma_1=\frac{98}{147-4\epsilon^2}\ge\frac23.
\end{equation}
Uniformly over all finite nonnegative pins and real frequencies,
\begin{equation}\label{eq:weakratio}
 R_\epsilon^{-1}\le S_1/S_0\le R_\epsilon,
 \qquad R_\epsilon=\frac{(1+\epsilon^2/4)^3}{(1-\epsilon^2/4)^2}.
\end{equation}
Thus accuracy $\eta<1/3$ with error at most $a$ requires
\begin{equation}\label{eq:weakcount}
 \E_jN\ge\frac{16L_a}{9\epsilon^4}.
\end{equation}
\end{theorem}
There is no finite uniform count over $\epsilon>0$, already at known dimension three. The excluded endpoint $\epsilon=0$ is not used as an admissible irreducible model. For the easier promise problem in which $\epsilon$ is known and the model is exactly one of~\eqref{eq:weak}, independent unpinned stationary snapshots and a variance test attain $O(\epsilon^{-4}\log(1/a))$ observations. This matches the exponent only for that known pair, not for general entropy estimation (Appendix~\ref{app:weak}).

\subsection{Fixed edges and growing distance}
\begin{theorem}[Distance acquisition]\label{thm:distance}
Let $n=m+2$, $m\ge1$. Let $K_0$ be the symmetric tridiagonal matrix with diagonal $3$ and adjacent entries $-1/2$, and define
\begin{equation}\label{eq:chain}
 K_1=K_0+e_me_{m+1}\T-e_{m+1}e_m\T,\qquad D=I.
\end{equation}
Both models are irreducible with $2I\prec(K_j+K_j\T)/2\prec4I$. Every nonzero edge has magnitude at least $1/2$, and every diagonal-loaded model is observable. Baseline entropy is $0$ versus at least $1/4$. With
\begin{equation}\label{eq:chainratio}
 t_m=e^{-2\asinh(1)(m-1)},\qquad
 R_m=(1+t_m/8)^2(1+t_m/2),
\end{equation}
the relative spectral sandwich holds uniformly over all real frequencies and finite nonnegative pins. For $\eta<1/8$,
\begin{equation}\label{eq:distancecount}
 \E_jN\ge\frac{2L_a}{\phi(R_m)}
 \ge4\left(\frac{128}{115}\right)^2L_a e^{4\asinh(1)(m-1)}.
\end{equation}
\end{theorem}
The equilibrium comparator $K_0$ retains symmetric terminal drift entries $(-1/2,-1/2)$, whereas the nonequilibrium model $K_1$ has entries $(+1/2,-3/2)$. Both directed links remain nonzero. Removing the terminal connection would disconnect the last coordinate and leave the stated model class. No physical edge tends to zero in this family.

For an upper-bandwidth-one matrix with nonzero superdiagonal entries $a_i$, the root observability determinant is $\prod_{i=0}^{n-2}a_i^{n-1-i}$, independent of the diagonal. In~\eqref{eq:chain} its magnitude is $2^{-n(n-1)/2}$. The obstruction is consequently poor information, not an exact dark mode. Weighted hidden-block resolvents and root Schur normalization prove the all-pinning relative estimate (Appendix~\ref{app:chain}). An absolute spectral estimate alone would not justify division by a possibly tiny spectrum.

At $n=10$, $a=0.05$, the unsimplified bound is approximately $9.83789\times10^{11}$ expected raw scalar measurements under either model (Fig.~\ref{fig:distance}). A deterministic integer cap must be at least $983{,}788{,}993{,}510$. This is not a laboratory time forecast, and no matching distance exponent is proved.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{fig02_chain_count.pdf}
\caption{A fixed-edge chain with an entropy-separated terminal perturbation. Both directed terminal links remain nonzero: their drift entries are $(-1/2,-1/2)$ in $K_0$ and $(+1/2,-3/2)$ in $K_1$. The curve evaluates the necessary bound $2L_a/\phi(R_m)$ at $a=0.05$ for expected raw scalar measurements in the fresh-record experiment. Points are analytical evaluations, not measured performance or elapsed time.}\label{fig:distance}
\end{figure}

\section{Noisy continuous acquisition}\label{sec:receiver}
A complete path contains infinitely many potential functionals. A nominal bandwidth is not a measurement count. We therefore specify the receiver, including where noise enters:
\begin{equation}\label{eq:receiver}
\begin{aligned}
 Z(t)&=\int_0^\infty\beta e^{-\beta s}X(t-s)\,ds,\\
 dV_t&=-\gamma V_t\,dt+\gamma Z(t)\,dt+\gamma\sqrt\nu\,dW_t,
 \qquad \beta,\gamma,\nu>0.
\end{aligned}
\end{equation}
Here $X$ is the stationary root process; the Brownian noise is independent of its entire history. All receiver parameters are known and identical between hypotheses. The noise is downstream of the signal pole and upstream of the receiver pole (Fig.~\ref{fig:receiver}). Its output PSD has noncompact support.

We permit either reset $V(0)=0$, with stationary unobserved $X,Z$, or a fully stationary receiver whose $V(0)$ is observed. In both cases each new record has a fresh independent stationary latent signal. Preparation time is not included in recorded duration.

\begin{theorem}[Receiver information and startup]\label{thm:receiver}
Suppose $R\ge1$, $R^{-1}\le S_1/S_0\le R$, $S_j\le M$ and $\rho=R-1$. For a record of duration $T$ under~\eqref{eq:receiver}, either KL direction obeys
\begin{align}
 D_T^{\rm reset}&\le\frac{\rho^2M^2\beta T}{16\nu^2},\label{eq:resetkl}\\
 D_T^{\rm stat}&\le\frac{\rho^2M^2}{4\nu^2}
 \left(c_{\rm init}+\frac{\beta T}{4}\right),\label{eq:statkl}\\
 c_{\rm init}&=\frac{\beta(3\beta+\gamma)}{(\beta+\gamma)^2}.\label{eq:init}
\end{align}
For the pairs in Theorems~\ref{thm:weak}--\ref{thm:distance}, $M=1/2$. For $R>1$, almost-surely stopping adaptive fresh-record tests with both errors at most $a$, where $0<a<1/2$, consequently require
\begin{align}
 \E_j\tau&\ge\frac{64\nu^2 L_a}{\beta\rho^2}
 &&\text{(reset)},\label{eq:resettime}\\
 \E_j[\beta\tau+4c_{\rm init}J]&\ge\frac{64\nu^2L_a}{\rho^2}
 &&\text{(stationary)}.\label{eq:stattime}
\end{align}
For $R=1$ the record laws coincide and discrimination is impossible. The corresponding entropy accuracies for $R>1$ are $\eta<1/3$ and $\eta<1/8$ for the weak-link and distance pair respectively.
\end{theorem}
The PSD ceiling is dimensional and must accompany the general bound. The normalized $M=1/2$ follows from identity diffusion and accretivity margin $2$ in the displayed pairs; it is not a universal ceiling for~\eqref{eq:ou}.

The continuous observed path is bijectively equivalent to $(V(0),Y)$, where
\begin{equation}\label{eq:pathinverse}
\begin{aligned}
 Y(t)&=\frac{V(t)-V(0)}\gamma+\int_0^tV(s)\,ds\\
 &=\int_0^tZ(s)\,ds+\sqrt\nu\,[W(t)-W(0)].
\end{aligned}
\end{equation}
Thus $\gamma$ removes no exact-path information for a reset receiver. Its effect survives in stationary startup information. The argument does not differentiate Brownian paths.

Pasemann and Rei\ss~\cite{pasemann_reiss} give Hellinger bounds for Gaussian covariance operators (Proposition~2.3 and Remark~2.4(b)) and a noisy-observation covariance representation (Lemma~3.2), without requiring commutativity. For the KL constants and receiver initialization considered here, Appendix~\ref{app:path} proves a finite-dimensional KL Hessian estimate, passes to complete paths using uniformly integrable likelihood ratios, and includes both startup cross-covariance blocks. Neither a stationary information rate nor finite-dimensional nonsingularity alone proves this finite-horizon result.

For weak links,~\eqref{eq:resettime} gives
\begin{equation}\label{eq:weaktime}
 \E_j\tau\ge\frac{256\nu^2L_a}{9\beta}\epsilon^{-4}.
\end{equation}
For fixed edges it gives
\begin{equation}\label{eq:chaintime}
 \E_j\tau\ge\frac{64\nu^2L_a}{\beta}
 \left(\frac{128}{115}\right)^2e^{4\asinh(1)(m-1)}.
\end{equation}
No matching continuous-time estimator is supplied. With freely available stationary starts, a duration-only lower bound is false: informative initial receiver samples can accumulate while the sum of arbitrarily short recorded durations tends to zero. This does not make physical preparation instantaneous.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{fig03_receiver.pdf}
\caption{The receiver model places independent positive observation noise after the signal pole. Exact continuous readout allows the known receiver pole to be inverted by the integral map~\eqref{eq:pathinverse}. Reset and observed stationary initialization have different information costs; stationary latent preparation is separately assumed in both.}\label{fig:receiver}
\end{figure}

\subsection{Why a sharp passband is insufficient}
An ideal hard-band covariance operator on a finite interval has infinitely many positive eigenvalues, even when most are small~\cite{karnik_etal}. For the actual weak-link pair, the filtered spectra differ on every passband about zero. Compact spectral support gives entire sample-path modifications; exact local observation then determines the whole path by measurable analytic continuation. Long-time covariance averages distinguish the two spectra, so the exact interval laws are mutually singular. Common independent hard-bandlimited noise does not cure that mechanism. Appendix~\ref{app:hardband} gives the proof. This unstable infinite-precision fact is a boundary of the observation model, not a realizable perfect-discrimination procedure or a new Gaussian singularity principle~\cite{schrofl_floerchinger}.

\section{Related identification results}\label{sec:related}
The observation and intervention classes determine the comparison. Lucente et al.~\cite{lucente_etal}, Section~IV.A, reconstruct entropy production in a two-dimensional Brownian gyrator from two scalar correlation measurements, assuming that only one bath temperature changes (Eqs.~9--11). Thus parameter variation for thermodynamic inference is an established strategy. Here diffusion is fixed, and the calibrated intervention changes drift diagonals in known dimension. Fixed-line intrinsic-noise network reconstruction has its own spectral-factor and structural assumptions~\cite{hayden_etal}; it does not by itself supply the additional real spectral direction used here.

Zhu et al.~\cite{zhu_etal} (Theorem~1) prove existence and uniqueness of the stationary-density potential and reversible/irreversible drift components for a given dissipative SDE; their learning method uses vector-valued state trajectories (Methods~C.2). This is not the same identifiability target as total hidden entropy from a scalar spectral family. Zweig et al.~\cite{zweig_etal} use full stationary distributions under additive vector interventions, with low-rank drift and distributional assumptions. Salehkaleybar~\cite{salehkaleybar} (Theorems~3.1 and~3.6) uses full observational and interventional means and covariances under row interventions: generic recovery up to global time scale is conditional on the stated spectral/rank and graph hypotheses. Remark~3.2 leaves rank genericity unproved. Neither ``one intervention'' nor an intervention count in those settings is a scalar measurement budget here.

Bi and Calhoun~\cite{cross_spectra} instead enlarge observation to two simultaneous channels. Their channel-separable cross-spectral witness diagnoses shared hidden drive. In the one-way OU benchmark, Appendix Proposition~4 gives exact entropy production for every coupling amplitude; Corollary~3 relates it to cross-spectral detectability at leading order. We retain one observed coordinate while enlarging control, so these are different routes beyond scalar blindness. We do not claim that a general cross spectrum identifies total entropy, nor that the present result subsumes nonlinear full-state learning.

LQO kernel construction, norm polarization, principal-minor irreducibility, OU circulation formulas, additive-compound algebra, covariance comparison and Gaussian information inequalities are all credited where used. The claimed scope is their specialized exact-identification and acquisition consequence for the model in Section~\ref{sec:model}. The literature comparison does not establish priority or exclude every possible overlap. Pinned public preprint versions control the statements cited here; equivalence to later journal versions has not been assumed.

\section{Verification and limitations}\label{sec:verification}
The general results above are analytical proofs. Exact rational examples, high-precision calculations and finite-algebra formal checks provide different kinds of assurance and do not replace those arguments.

The inherited Lean package contains twenty finite-matrix algebra theorems for matrix-power walks, observability determinants, diagonal-loading invariance and the repaired chain's actual two-way edges. A bounded extension adds twenty accepted theorems and three definitions in five proof modules: Cartesian-grid polynomial uniqueness and rational cross identity; cancellation-safe polynomial endpoint return; root and query-count implications; actual matrix congruence; and explicit regression counterexamples. The twenty inherited theorems were unchanged and \emph{not recompiled} in that extension. The extension's clean rebuild and independent reimport succeeded; three deliberately false controls were rejected. Its audited axioms are \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

These finite algebra statements do not formalize the physical spectral representation or degree bounds, positive-Gram coprimality, fit-rank observability, data-to-realization recovery, restricted skew-space determinant invariance, entropy, randomized success, stability, resolvents, SDEs, Gaussian measures, KL or complete-path acquisition. In particular, the physical theorems are not inferred merely by counting accepted declarations. Appendix~\ref{app:verification} specifies the formal interfaces and computational failures.

The principal operational gap is a useful constructive finite-record reconstruction theorem under quantitative conditioning assumptions. The conditional interval procedure takes valid spectral-error bounds as input and does not derive them from trajectories. Illustrative double-precision Gram inverses include a Cholesky failure and substantial error; successful high-precision inversions of synthesized exact moments do not measure acquisition cost.

Further exclusions are unknown dimension, intervention-dependent or singular diffusion, mixed time-reversal parity, detector miscalibration, sparse actuation, negative softening, within-record feedback, and preparation-aware total time or work. The results do not classify the labeled drift quotient or prove optimal exact query counts. The distance lower bound has no matching upper exponent. The receiver bounds depend on the specific placement and initialization of noise, not on a generic bandwidth slogan.

\section{Research method and contributions}\label{sec:contributions}
Mark Gladden directed and commissioned the research and manuscript work at EQP AI. AI systems contributed substantively to the derivations, proof drafts, literature comparison, coding, internal criticism, bounded formalization and manuscript preparation. Internal AI review is not independent human peer review. No candidate-specific claim of human proof derivation or completed external mathematical validation is made.

The reproducibility materials distinguish unchanged source derivations from the present exposition, retain failures alongside successful controls, and identify the accepted formal scope. Figures are deterministic schematics or direct evaluations of displayed analytical bounds. They do not report measured apparatus performance. The cited researchers supplied the established results identified in the text; citation implies neither participation nor endorsement.

\section*{Availability}
The accompanying review materials provide editable LaTeX, figure scripts and values, a claims-to-evidence map, bibliographic version records, verification receipts and a self-critique. A public versioned archive and a clean-machine formal-environment release have not been established. Primary-source PDFs retained for research are not part of this manuscript's redistribution package.

\clearpage\onecolumn\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\section{Observable offsets and exact entropy equality}\label{app:exact}
\subsection{From a norm surface to a real orthogonal realization}
Let $h(z)=c\T(A+zI)^{-1}$, with real $A,c$ and positive-stable $A$. Equality of $\norm{h(z)}^2$ on a nonempty open complex region implies equality of the corresponding real-analytic functions throughout a connected common region free of poles. In particular, choose a real $z_0$ there. The mixed Taylor coefficients in~\eqref{eq:gram} are uniquely determined because $(z-z_0,\bar z-z_0)$ is an invertible complex linear change of the two real coordinates. They are real Gram products because the expansion rows $v_i$ are real.

The matrix algebras generated by $A$ and by $B_0=(A+z_0I)^{-1}$ are equal: the inverse of each invertible matrix is a polynomial in that matrix by Cayley--Hamilton. Hence observability of $(c\T,A)$ implies that the rows $c\T B_0^i$, $0\le i<n$, span $\R^n$. Right multiplication by invertible $B_0$ preserves that rank, proving $V$ in~\eqref{eq:recover} invertible. Equality of the norm surfaces gives the same positive-definite $M_0$ and the same nonsymmetric $M_1$. Equations~\eqref{eq:recover}--\eqref{eq:arec} therefore recover the whitened drift up to real orthogonal similarity, without a minimum-phase or simple-eigenvalue hypothesis.

For an invertible real coordinate change $x=Ry$, the drift, diffusion and covariance become $R^{-1}KR$, $R^{-1}DR\invT$ and $R^{-1}CR\invT$. Substitution in~\eqref{eq:entropy}, followed by cyclicity of trace, proves invariance. This differs from physically replacing $K$ by a diagonally similar matrix while leaving $D$ unchanged; the latter may change entropy.

\subsection{A fixed-matrix resultant argument}
Let $F(x)=\det(K+\diag x)$. By Al Ahmadieh's Lemma~5.1~\cite{al_ahmadieh}, irreducibility of the fixed matrix implies irreducibility of $F\in\R[x_0,\ldots,x_{n-1}]$. Irreducibility persists after adjoining $s$. The polynomial automorphism $x_i=\kappa_i+s$ then yields an irreducible
\begin{equation}
 p(s,\kappa)=\det(K+\diag\kappa+sI).
\end{equation}
It is monic in $s$. Gauss's lemma makes it irreducible in $\R(\kappa)[s]$. Its root principal cofactor $p_0(s,\kappa)$ is monic of $s$-degree $n-1$, so $p$ and $p_0$ are coprime over that field. Their $s$-resultant is a nonzero polynomial in $\kappa$.

At controls away from its zero set, the scalar transfer $e_0\T(K_\kappa+sI)^{-1}e_0=p_0/p$ has denominator degree $n$ without cancellation. Its given $n$-state realization is then minimal and in particular observable. Thus
\begin{equation}\label{eq:obsdet}
 P_K(\kappa)=\det\begin{pmatrix}e_0\T\\e_0\T K_\kappa\\\vdots\\e_0\T K_\kappa^{n-1}\end{pmatrix}
\end{equation}
is not the zero polynomial. This proof does not vary off-diagonal edge weights and does not assume their genericity.

Choose a positive observable offset in the open data set. A small common change $\kappa\mapsto\kappa+u\mathbf1$ stays inside that set, including small negative changes relative to the offset without any negative physical pin. The common-loading argument identifies loaded entropy on a nonempty open set of offsets.

Let $\lambda_*>0$ be smaller than the minimum eigenvalue of both baseline symmetric parts. For $\kappa_i>-\lambda_*/2$, both loaded symmetric parts remain positive definite. This convex open region contains the nonnegative orthant and the baseline. The inverse Lyapunov operator exists there, and its entries are real analytic; its positive covariance has an analytic inverse. Thus~\eqref{eq:entropy} is real analytic. Equality on the open good-offset set extends over this connected region, including $\kappa=0$. This proves Theorem~\ref{thm:complete}.

Write the nonzero polynomial $P_K(\kappa)$ as the sum of homogeneous parts. At least one is nonzero and has a Lebesgue-null zero set in the positive orthant. A law absolutely continuous with respect to Lebesgue measure assigns this set probability zero. Outside that set, $P_K(tb)$ is a nonzero univariate polynomial, so it has finitely many zeros. At good $t$, the Gram data force any matching competitor to be observable. Taking good $t\downarrow0$ and using continuity proves Corollary~\ref{cor:pattern}. The null set depends on the fixed true $K$, not on each competitor; no uncountable union over competitors is used. Non-atomicity alone does not suffice: $B=AI$ with a positive continuously distributed scalar $A$ is supported on common-loading rays and leaves the dark pair of Appendix~\ref{app:dark} unobservable.

\section{A connected dark rotation}\label{app:dark}
The common-loading counterexample uses $D=I_4$ and
\begin{equation}
 K_p=\begin{pmatrix}3&-1/4&-1/4&-1/4\\-1/4&3&0&0\\-1/4&0&3&0\\-1/4&0&0&3\end{pmatrix},\qquad
 A=\begin{pmatrix}0&0&0&0\\0&0&1&-1\\0&-1&0&1\\0&1&-1&0\end{pmatrix},\qquad K_a=K_p+\tfrac12A.
\end{equation}
Both graphs are strongly connected through the root. Their common symmetric part has least eigenvalue $3-\sqrt3/4>0$. The hidden bright direction $(1,1,1)$ couples to the root, and its orthogonal two-dimensional complement is invariant. The added skew matrix acts only on that complement. For all regular complex $z$,
\begin{equation}
 e_0\T(K_p+zI)^{-1}=e_0\T(K_a+zI)^{-1}
 =\frac{(16(z+3),4,4,4)}{16z^2+96z+141}.
\end{equation}
Consequently the common-shift scalar susceptibility and noise agree identically. The passive entropy is zero. On the dark plane the active drift has damping $3$ and rotation frequency $\sqrt3/2$, so its entropy is $2(\sqrt3/2)^2/3=1/2$.

For $B=\diag(1,2,3,5)$, direct symbolic evaluation gives
\begin{equation}
 P_{K_p}(tb)=-3t^3/32,\qquad P_{K_a}(tb)=-t^2(6t+7)/64.
\end{equation}
Both are observable for every $t>0$. This verifies this pattern for this pair only. A separate moving-dark construction in the retained exact-query evidence shows that distinct pattern entries do not imply universal observability.

\section{Finite surface recovery and the rank test}\label{app:grid}
At a fixed offset write $p(z)=z^n+\sum_{i<n}a_iz^i$ and $r_0(z)=\sum_{i<n}r_i z^i$. With $R_0$ the matrix of rows $r_i$ and $H=R_0DR_0\T$, the numerator in~\eqref{eq:rational} is $\sum_{i,j<n}H_{ij}z^iw^j$. Its degree in either variable is at most $n-1$; the denominator has bidegree $(n,n)$. On $z=u+i\sqrt v$, $w=u-i\sqrt v$, their weighted degrees for weights $(1,2)$ are at most $2n-2$ and $2n$ respectively.

For any two normalized forms in the fitted symmetric coefficient space, the cross-numerator has degree at most $4n-2$ in $u$ and $2n-1$ in $v$. If their denominator values are nonzero on a $(4n-1)\times2n$ Cartesian grid and the ratios agree there, fix $v$ at a grid node and use the univariate root bound in $u$. Then apply the root bound in $v$ to each coefficient in $u$. The entire cross-numerator vanishes. In particular, finite data determine the admitted physical rational function.

The adjugate row coefficients are an invertible triangular change of the observability Krylov rows. At an observable offset $H\succ0$. Its invertible coefficient matrix means the coefficient polynomials of the numerator, viewed as a polynomial in $w$, span every $z$-polynomial of degree at most $n-1$. Their greatest common divisor is therefore one. No factor of $p(z)$ can divide the numerator; the same argument applies to $p(w)$. This proves coprimality with $p(z)p(w)$, including repeated roots. Substitution from $(z,w)$ to $(u,\omega)$ is invertible. A common divisor in $(u,v)$ would remain a common nonconstant divisor after $v=\omega^2$, contradicting the preceding result.

A homogeneous null direction in the normalized linear fit would produce another numerator and denominator agreeing with the physical data after a sufficiently small scalar perturbation, with no zero denominator on the finite grid. The grid identity and coprimality force the alternative denominator to be a polynomial multiple of the physical denominator. Their weighted degrees and shared top term $(u^2+v)^n$ force this multiplier to be one. The numerator is then fixed too. Thus the fit has full column rank.

Conversely, if the model is unobservable, an orthogonal observable decomposition gives an $\ell<n$ state realization with positive observable diffusion. Multiplication of its numerator and denominator by $s(z)s(w)$ for distinct monic real polynomials $s$ of degree $n-\ell$ gives distinct coefficient vectors in the fitted normalized space, all with the same surface. Such polynomials can be chosen with no physical grid zero. Hence the fit is deficient. This establishes the exact equivalence of full rank and observability.

The symmetric coefficient convention is $z^iw^j+z^jw^i$ for $i<j$, and $z^iw^i$ on the diagonal. Numerator coefficients are therefore $H_{ij}$ without an extra factor of two. Denominator coefficients of $z^iw^n+z^nw^i$ are $a_i$. The identity $r_0(z)(zI+K+tB)=p(z)e_0\T$ gives
\begin{equation}
 r_0(K+tB)=a_0e_0\T,\qquad
 r_i(K+tB)=a_i e_0\T-r_{i-1}\quad(1\le i<n),\qquad r_{n-1}=e_0\T,
\end{equation}
where the first $r_0$ on the left denotes the constant row coefficient. These relations give~\eqref{eq:companion}. At observable offsets $R_0$ is invertible, so the physical model and $(T,H)$ differ by an entropy-preserving congruence.

\section{Polynomial return and query counts}\label{app:counts}
For any positive-stable drift, let $J=KC-D$. The Lyapunov equation makes $J$ skew. Direct multiplication gives $KJ+JK\T=KD-DK\T$. Expanding~\eqref{eq:entropy} or using $K-DC^{-1}=JC^{-1}$ yields~\eqref{eq:circulation}. This is the established OU circulation identity~\cite{godreche_luck}.

On the $d$-dimensional real skew space, $\mathcal W(K+tB)$ is affine in $t$, and $\mathcal W(B)$ is diagonal in the elementary skew basis with entries $b_i+b_j$. Therefore $q(t)$ has degree $d$ and leading coefficient~\eqref{eq:qlead}. Its eigenvalues are pairwise sums of drift eigenvalues, the classical additive-compound relation~\cite{banaji}. At $t\ge0$, all real factors are positive and nonreal factors occur in conjugate pairs. Hence $q(t)>0$.

The adjugate has degree at most $d-1$. In~\eqref{eq:circulation}, both $KD-DK\T$ and the trace multiplier $(K+tB)\T D^{-1}$ are affine in $t$, giving $\deg h\le d+1$. If $BD=DB$, the right-hand side is constant and $BD^{-1}$ is symmetric. Its trace pairing with any skew matrix vanishes, so $\deg h\le d-1$.

If $R_0(K+tB)=TR_0$, then
\begin{equation}
 \mathcal W(T)(R_0XR_0\T)=R_0\mathcal W(K+tB)(X)R_0\T.
\end{equation}
Congruence is an invertible map of the skew space, so the restricted operators have identical determinants. This supplies the actual unreduced $q(t)$ from each offset. It does not require the recovered coordinates at different offsets to agree. With the common known $q_d$, $d$ distinct nodes determine $q-q_dt^d$. In the full class, $d+2$ distinct nodes determine $h$; in the commuting class, $d$ suffice. The same nodes serve both tasks. Polynomial interpolation remains valid for zero or lower-degree $h$ and for cancellations between $q$ and $h$.

To count exceptional controls, expand~\eqref{eq:obsdet} along its first row. For a hidden column $k$, each walk contributing to $(K_\kappa^j)_{0k}$ needs at least one fixed off-diagonal step. Its degree in diagonal controls is at most $j-1$. Summing across rows gives
\begin{equation}
 \deg P_K\le\sum_{j=1}^{n-1}(j-1)=r.
\end{equation}
Adding $a e_0e_0\T$ to $K$ changes each Krylov row by a linear combination of preceding rows, with unit leading coefficient. Thus $P_K$ is independent of $\kappa_0$. Since it is a nonzero polynomial, the elementary finite-grid root bound for the hidden $b_i$ gives
\begin{equation}
 \Pr\{P_K(b)=0\}\le r/q\le1/2
\end{equation}
when $r>0$. On the complementary event, $P_K(tb)$ is nonzero and has at most $r$ roots. Among $r+k_*$ distinct positive offsets at least $k_*$ are accepted. For $n=2$, $r=0$ and irreducibility already makes every offset observable. Repeated independent draws thus have expected count at most two. A successful data rank certificate suffices even if the particular sufficient event $P_K(b)\ne0$ fails.

A matching competitor shares the queried grids, so full rank forces the same canonical coefficients at each accepted offset. It has identical $q,h$ values and known $q_d$, and the same class-specific degree bounds. Polynomial uniqueness returns identical baseline entropy. This proves correctness against all matching same-dimensional candidates, not merely local parameter identifiability.

\section{Finite Gaussian experiments and stopping}\label{app:stat}
For deterministic observation functionals with Fourier transforms $\widehat\ell_i$, the covariance quadratic form of a coefficient vector $a$ is the integral of $S(\omega)|\sum_i a_i\widehat\ell_i(\omega)|^2/(2\pi)$. The formula extends to point observations and finite-variance limits. The relative PSD sandwich therefore gives
\begin{equation}
 R^{-1}\Sigma_0\preceq\Sigma_1\preceq R\Sigma_0.
\end{equation}
Their nullspaces agree. On the common support of rank $r_0\le q$, the eigenvalues $\lambda_i$ of $\Sigma_0^{-1/2}\Sigma_1\Sigma_0^{-1/2}$ lie in $[R^{-1},R]$. The Gaussian formula gives
\begin{equation}
 \KL(\mathcal N(0,\Sigma_1)\Vert\mathcal N(0,\Sigma_0))
 =\frac12\sum_{i=1}^{r_0}(\lambda_i-1-\log\lambda_i)
 \le\frac q2\phi(R).
\end{equation}
The upper endpoint dominates the lower one because $R-R^{-1}-2\log R\ge0$ for $R\ge1$. Interchanging the models proves the reverse bound. Any common randomized degradation reduces KL by data processing. This covariance-to-law method has a direct predecessor in Bakshi et al.~\cite{bakshi_etal}; our physical relative-PSD estimates supply its input.

Let the common adaptive policy choose the next pins, finite observation vector and possible detector using the completed-history sigma field. It may also stop there. Conditional on the selected design, the next latent record is fresh with the specified stationary law. The policy's design kernel is identical under both models, so the conditional contribution to KL is at most $q\phi(R)/2$. Pad with common null symbols after almost-sure stopping. The finite-round chain rule, followed by the increasing-sigma-field KL limit and monotone convergence of the charged nonnegative count, yields
\begin{equation}
 \KL(P_j^{\rm transcript}\Vert P_{1-j}^{\rm transcript})\le\tfrac12\phi(R)\E_jN.
\end{equation}
This is the conditional-record version of stopped change-of-measure reasoning~\cite{kaufmann_etal}. An infinite expected count simply makes the bound vacuous. A test with each error at most $a<1/2$ has binary KL at least $L_a$. An entropy estimator within $\eta$ of two targets separated by more than $2\eta$ induces such a test by thresholding. An always-narrow honest interval similarly identifies which target it contains on its coverage event. These give Proposition~\ref{prop:finitekl}.

\section{Weak-link calculations and the known-pair test}\label{app:weak}
The symmetric-part eigenvalues of~\eqref{eq:weak} are $3$ and $3\pm\sqrt{\epsilon^2+1/4}$, hence the stated margin. The observability determinants are $-\epsilon^2/2$ and $+\epsilon^2/2$, independent of the diagonal. Solving the baseline Lyapunov equation gives
\begin{equation}\label{eq:weakvars}
 v_0=\frac{35}{3(35-4\epsilon^2)},\qquad
 v_1=\frac{1911-44\epsilon^2}{(147-4\epsilon^2)(39-4\epsilon^2)},
\end{equation}
and substitution in~\eqref{eq:entropy} gives~\eqref{eq:weakentropy}.

At any loaded frequency let $H_j$ be the hidden $2\times2$ shifted block and $x=3+\kappa_0+i\omega$. Schur inversion yields
\begin{equation}
 f_j=|x|^{-2}\,
 \frac{1+\epsilon^2\norm{e_1\T H_j^{-1}}^2}
 {|1-\epsilon^2(H_j^{-1})_{11}/x|^2}.
\end{equation}
Both $\norm{H_j^{-1}}$ and $|x|^{-1}$ are at most $1/2$. With $r_\epsilon=\epsilon^2/4\le1/16$, each ratio to $|x|^{-2}$ lies between $(1+r_\epsilon)^{-2}$ and $(1+r_\epsilon)/(1-r_\epsilon)^2$. Comparing the alternatives gives~\eqref{eq:weakratio}. Moreover
\begin{equation}
 R_\epsilon-1=\frac{r_\epsilon(5+2r_\epsilon+r_\epsilon^2)}{(1-r_\epsilon)^2}
 \le6r_\epsilon=\tfrac32\epsilon^2.
\end{equation}
Since $\phi(1+\rho)\le\rho^2/2$, transcript KL is at most $9\epsilon^4\E_jN/16$, proving~\eqref{eq:weakcount}.

For the known-pair upper bound, put $d_v=v_0/v_1-1$. Exact algebra from~\eqref{eq:weakvars} gives
\begin{equation}
 d_v=\frac{8\epsilon^2(4\epsilon^2+189)}{3(35-4\epsilon^2)(1911-44\epsilon^2)}
 \ge\frac{24}{3185}\epsilon^2,\qquad 0<d_v<1.
\end{equation}
Given independent zero-pin snapshots, threshold $N^{-1}\sum_iX_i^2$ at $(v_0+v_1)/2$. Under either model, an error entails a relative variance deviation of at least $a_v=d_v/[2(1+d_v)]\ge6\epsilon^2/3185$. The elementary chi-square Chernoff bound gives error at most $2\exp(-Na_v^2/8)$. Thus
\begin{equation}
 N\ge128(3185/24)^2\epsilon^{-4}\log(2/a)
\end{equation}
is sufficient. The constants are conservative. The test presupposes both the exact alternatives and known $\epsilon$, and counts independently prepared snapshots, not the time to prepare them.

\section{Fixed-edge locality with relative normalization}\label{app:chain}
For the chain in~\eqref{eq:chain}, every symmetric part is $K_0$. The baseline covariance satisfies $\tfrac14I\preceq C\preceq\tfrac12I$, obtained by integrating the bounds on $\norm{e^{-K\T t}z}^2$. Let $A=e_me_{m+1}\T-e_{m+1}e_m\T$ and $J=KC-I$. Then
\begin{equation}
 K-K\T=JC^{-1}+C^{-1}J,\qquad
 \sigma=\tr(C^{-1}J\T J).
\end{equation}
Since $\norm{C^{-1}}\le4$, $2\norm A_F\le8\norm J_F$. Since $C^{-1}\succeq2I$ and $\norm A_F^2=2$, the active entropy is at least $1/4$. Symmetry makes the passive entropy zero.

For observability, $(T^j)_{0k}=0$ if $k>j$ for an upper-bandwidth-one matrix. Reaching column $j$ in exactly $j$ steps requires the unique forward path, so $(T^j)_{0j}=\prod_{i<j}a_i$. Its root observation matrix is triangular and has determinant $\prod_i a_i^{n-1-i}$. This depends on no diagonal entry, proving observability under every pin.

Delete the root and let $H_j$ be the loaded complex hidden block, $G_j=H_j^{-1}$ and $V_j=G_jG_j^*$. In the hidden-block identities below, $A$ denotes the restriction of the terminal skew perturbation to those hidden coordinates. The hidden block $H_j$ has accretivity margin at least $2$. Let $E=\{m,m+1\}$, $\ell=m-1$, $\alpha=\asinh(1)$, and assign hidden vertex $i$ the weight $e^{\alpha\min(i-1,\ell)}$. Denote the resulting diagonal matrix by $W$. Terminal vertices receive equal weights, so both the reciprocal terminal edge and active skew edge commute with $W$. Pins and the frequency term commute too. The changed reciprocal chain edges satisfy
\begin{equation}
 \norm{WH_jW^{-1}-H_j}\le\sinh\alpha=1,\qquad
 \norm{W^{-1}H_jW-H_j}\le1.
\end{equation}
A Neumann resolvent estimate using $\norm{H_j^{-1}}\le1/2$ yields
\begin{equation}
 \norm{WG_jW^{-1}},\ \norm{W^{-1}G_jW}\le1.
\end{equation}
Both orientations are needed: they bound row and column transfer to $E$, and also imply $\norm{WV_jW^{-1}},\norm{W^{-1}V_jW}\le1$ through the adjoint relation. With $e=e_1$ and $t_m=e^{-2\alpha\ell}$, the identities
\begin{equation}
 G_1-G_0=-G_1AG_0,\qquad
 V_1-V_0=-G_1AV_0-V_1A^*G_0^*
\end{equation}
give $|(G_1-G_0)_{11}|\le t_m$ and $|(V_1-V_0)_{11}|\le2t_m$.

Now let $b=1/2$, $x=3+\kappa_0+i\omega$, $h_j=(G_j)_{11}$, and $g_j=(x-b^2h_j)^{-1}$. Root Schur inversion gives
\begin{equation}
 f_j=|g_j|^2[1+b^2(V_j)_{11}].
\end{equation}
Full-system accretivity yields $|g_j|\le1/2$. The identity $g_1/g_0-1=b^2(h_1-h_0)g_1$ bounds the modulus by $t_m/8$. Each bracket is at least one and their difference is at most $t_m/2$, so their ratio is at most $1+t_m/2$. Swapping the alternatives proves both ratio directions with~\eqref{eq:chainratio}. This root normalization, rather than division by a lower-bounded absolute PSD, is why the estimate survives arbitrarily large pins and frequencies.

Finally $R_m-1=3t_m/4+9t_m^2/64+t_m^3/128\le115t_m/128$. Proposition~\ref{prop:finitekl} and $\phi(1+\rho)\le\rho^2/2$ yield both bounds in~\eqref{eq:distancecount}. The plotted values use the unsimplified expression with high-precision $\log(1+\rho)$ to avoid cancellation.

\section{Complete-path KL and stationary startup}\label{app:path}
\subsection{A noncommuting finite-dimensional bound}
Let $A_j=N+C_j$ with $N\succ0$ and $C_j\succeq0$. Whiten by $N$, so both $A_j\succeq I$, and put $\Delta=C_1-C_0$. Along $A_s=A_0+s\Delta$, the Hessian of $f(A)=-\log\det A$ satisfies
\begin{equation}
 \frac{d^2}{ds^2}f(A_s)=\tr(A_s^{-1}\Delta A_s^{-1}\Delta)
 =\norm{A_s^{-1/2}\Delta A_s^{-1/2}}_F^2\le\norm\Delta_F^2.
\end{equation}
Centered covariance KL is one-half of the Bregman remainder of $f$. Integrating $1-s$ over $[0,1]$ and undoing whitening gives, in either direction,
\begin{equation}\label{eq:hessian}
 \KL(\mathcal N(0,A_1)\Vert\mathcal N(0,A_0))
 \le\tfrac14\norm{N^{-1/2}(C_1-C_0)N^{-1/2}}_F^2.
\end{equation}
No commutation or definite sign of $\Delta$ is assumed. Pasemann and Rei\ss~\cite{pasemann_reiss} (Proposition~2.3, Remark~2.4(b), Lemma~3.2) provide the closely related Hilbert--Schmidt covariance and noncommuting noisy-observation setting; their Hellinger result is not substituted for the KL constant derived here.

\subsection{From projections to the whole path}
The map~\eqref{eq:pathinverse} and the inverse Volterra equation
\begin{equation}
 V(t)=V(0)+\gamma Y(t)-\gamma\int_0^tV(s)\,ds
\end{equation}
are continuous linear maps on the relevant continuous-path spaces. A reset receiver thus gives exactly the information in $Y$, and a stationary receiver in $(V(0),Y)$.

For reset, let $\mathcal F_q$ contain the normalized increments of $Y$ on the dyadic partition of $[0,T]$ into $2^q$ intervals. These sigma fields are nested and generate the full continuous-path Borel sigma field. Each vector has covariance $\nu I+C_{j,q}$, where $C_{j,q}$ is a compression of the signal covariance operator $C_{j,T}$ on $L^2[0,T]$. Equation~\eqref{eq:hessian} gives the uniform bound
\begin{equation}
 D(P_1|_{\mathcal F_q}\Vert P_0|_{\mathcal F_q})
 \le K_T:=\frac{\norm{C_{1,T}-C_{0,T}}_{\rm HS}^2}{4\nu^2}.
\end{equation}
This does not treat white noise as an $L^2$-valued Gaussian variable with trace-class identity covariance.

To exclude singularity at the limit, let $L_q$ be the finite likelihood ratio under $P_0$. Consistency makes it a nonnegative unit-mean martingale. Since $\E_0L_q\log L_q\le K_T$ and $x\log x\ge-1/e$,
\begin{equation}
 \E_0[L_q\mathbf1_{L_q>A}]\le\frac{K_T+1/e}{\log A}\qquad(A>1).
\end{equation}
The martingale is uniformly integrable and converges in $L^1$ to $L$ with mean one. On every cylinder event, integration against $L$ agrees with $P_1$; uniqueness on the generated sigma field gives $P_1=L P_0$. Fatou's lemma for $x\log x+1/e$ bounds full-path KL by $K_T$. Reversing the roles proves mutual absolute continuity and the reverse bound. Conditional Jensen also identifies the limit of projected KL with full KL. Finite-dimensional nonsingularity without this uniform entropy control would not suffice.

\subsection{Fourier constants}
Write $\Delta F=|H_\beta|^2(S_1-S_0)$ for the filtered signal PSD difference, where $H_\beta(\omega)=\beta/(\beta+i\omega)$. Its covariance difference is $\Delta r$. Then
\begin{equation}
 \norm{C_{1,T}-C_{0,T}}_{\rm HS}^2
 =\int_{-T}^T(T-|u|)|\Delta r(u)|^2\,du
 \le\frac{T}{2\pi}\int_\R|\Delta F(\omega)|^2\,d\omega.
\end{equation}
Relative spectral closeness and the common ceiling imply $|S_1-S_0|\le\rho M$. Since
\begin{equation}
 \frac1{2\pi}\int_\R|H_\beta(\omega)|^4\,d\omega=\frac\beta4,
\end{equation}
we obtain~\eqref{eq:resetkl}. The Fourier factor and Gaussian Hessian factor have separate origins.

\subsection{Startup and its cross terms}
For a stationary receiver, write
\begin{equation}
 V(0)=A+\eta,\qquad A=\int_0^\infty\gamma e^{-\gamma s}Z(-s)\,ds,
 \qquad \eta\sim\mathcal N(0,\nu\gamma/2).
\end{equation}
The receiver-noise term is independent of the signal and of future Brownian increments. Include $V(0)$ in every projection above. Let $a_0=\Delta\Var(A)$ and $b_0(t)=\Delta\Cov(A,Z(t))$. The squared noise-whitened perturbation norm is
\begin{equation}\label{eq:startupblocks}
 \frac{a_0^2}{(\nu\gamma/2)^2}
 +\frac{2\norm{b_0}_{L^2[0,T]}^2}{(\nu\gamma/2)\nu}
 +\frac{\norm{\Delta C_T}_{\rm HS}^2}{\nu^2}.
\end{equation}
The factor two includes both off-diagonal covariance blocks. Conditioning on $V(0)$ and then retaining the old unconditional future covariance would incorrectly discard this information.

With $L_\gamma(\omega)=\gamma/(\gamma+i\omega)$, direct integration gives
\begin{align}
 B_{22}&=\frac1{2\pi}\int|L_\gamma|^2|H_\beta|^2
 =\frac{\beta\gamma}{2(\beta+\gamma)},\\
 B_{24}&=\frac1{2\pi}\int|L_\gamma|^2|H_\beta|^4
 =\frac{\beta\gamma(2\beta+\gamma)}{4(\beta+\gamma)^2}.
\end{align}
Here and below the integrals are over the real frequency line. We have $|a_0|\le\rho M B_{22}$ and $\norm{b_0}_{L^2[0,T]}^2\le\rho^2M^2B_{24}$ by Parseval and restriction from the full line. Substituting into one-quarter of~\eqref{eq:startupblocks} gives~\eqref{eq:statkl}--\eqref{eq:init}. The formulas are continuous at $\beta=\gamma$.

For successive fresh records, the conditional KL chain rule used in Appendix~\ref{app:stat} sums the duration terms and, for stationary initialization, one startup term per record. Padding after almost-sure stopping and taking increasing sigma fields proves~\eqref{eq:resettime}--\eqref{eq:stattime} when $M=1/2$.

The startup distinction is substantive. At $\epsilon=1/2$, $\beta=\gamma=\nu=1$, exact Lyapunov calculations give stationary receiver variances $1744981/3136704$ and $8483537/15263424$. They differ, so independent observed starts alone distinguish the alternatives. Taking $J$ records each of duration $J^{-2}$ supplies $J$ informative initial values while total recorded duration is $J^{-1}$. This refutes a duration-only bound in the free-stationary-start experiment, while saying nothing about physical preparation time.

Identical detector noise is also essential. If $\nu$ differed between the hypotheses at fixed $\gamma$, quadratic variation $[V]_T=\gamma^2\nu T$ would identify that difference from any exact positive-duration path. The theorem excludes this extra channel by fixing receiver parameters across candidates.

\section{Hard-band singularity for the actual pair}\label{app:hardband}
The classical hard-band covariance operator on $L^2[0,T]$, with kernel $\sin[\Omega(t-s)]/[\pi(t-s)]$, is injective and has infinite rank. Indeed, a zero quadratic form would force the entire Fourier transform of a compactly supported function to vanish on an open frequency interval and hence identically. Its rapidly decaying prolate eigenvalues are positive, not zero~\cite{karnik_etal}.

For a simple comparison, multiply its spectrum by a constant $c>0$, $c\ne1$. Normalized coordinates in the covariance eigenbasis are independent Gaussians of variance one or $c$. Their empirical mean square distinguishes the models almost surely, although $c$ can be arbitrarily close to one. Every positive-duration exact-path experiment therefore has infinite KL in both directions. Effective time-bandwidth concentration is not an exact rank statement.

The same problem arises within the actual weak-link pair. At zero frequency the hidden inverse entries and squared row norms are
\begin{equation}
 h_0=12/35,\quad h_1=4/13,\qquad v_0=148/1225,\quad v_1=148/1521.
\end{equation}
The root half-spectrum is $(1+\epsilon^2v_j)/(3-\epsilon^2h_j)^2$. Both $h_0>h_1$ and $v_0>v_1$, with positive denominators, so the spectra differ at zero and on a positive-measure subset of every passband about zero.

For any centered stationary Gaussian process with spectrum supported on $[-\Omega,\Omega]$, put $v=\Var[Z(0)]$. Its mean-square derivatives $\xi_k$ at zero satisfy $\E|\xi_k|^2\le v\Omega^{2k}$. Therefore for every finite $r$,
\begin{equation}
 \E\sum_{k\ge0}\frac{|\xi_k|r^k}{k!}\le\sqrt v\,e^{\Omega r}<\infty.
\end{equation}
The Taylor series gives an entire modification, almost surely on all bounded complex disks. Its covariance agrees with the spectral representation by the absolutely convergent exponential expansion. An exact local real path determines derivatives by countable finite-difference limits and hence the entire path by Taylor evaluation. This is a measurable continuation on the probability-one set of entire paths, although it is catastrophically unstable.

The filtered OU spectra are bounded, compactly supported and unequal. Fourier uniqueness gives a lag $a$ where their covariance functions differ. With
\begin{equation}
 M_L=L^{-1}\int_0^L Z(t)Z(t+a)\,dt,
\end{equation}
Gaussian fourth-moment factorization and $r\in L^2(\R)$ give $\Var(M_L)\le2\norm r_2^2/L$. Along $L=2^k$, Chebyshev and Borel--Cantelli yield almost-sure convergence to the model's covariance at lag $a$. Thus a measurable event of the continued local path has probability one under one alternative and zero under the other. Their exact interval laws are mutually singular. Adding common independent Gaussian noise with bounded spectrum in the same compact passband preserves the entire modification and spectral difference, so it does not repair this pathology.

A noiseless causal first-order signal filter is likewise not a count model: for continuous $X$, the smooth observed $Z$ satisfies $X=Z+Z'/\beta$ in the interval interior. These facts justify specifying noise placement and initialization in Section~\ref{sec:receiver}. They neither claim realizable stable analytic continuation nor contradict the finite noisy-path KL theorem.

\section{A conditional spectral-error enclosure}\label{app:interval}
Suppose each queried half-PSD has a supplied valid absolute bound $|\widehat f_i-f_i|\le\varepsilon_i$. Write the selected normalized fit as $X\theta=y$, with numerator and denominator blocks $\theta=(\alpha,\beta_c)$, and choose an exact left inverse $B_L$ for the observed selected design. Let $U$ and $V_c$ evaluate the numerator and unknown denominator bases, and let $q_{\rm lead}$ be the evaluated fixed leading part. Define
\begin{equation}
 \widehat X=[U,-\diag(\widehat f)V_c],\quad
 \widehat y=\diag(\widehat f)q_{\rm lead},\quad
 B_L\widehat X=I,\quad
 \widehat\theta=B_L\widehat y=(\widehat\alpha,\widehat\beta_c).
\end{equation}
Then set
\begin{equation}
 A=|B_L|\diag\varepsilon,\qquad M=A|V_c|,\qquad
 c=A|q_{\rm lead}+V_c\widehat\beta_c|.
\end{equation}
The exact perturbation identity implies componentwise
\begin{equation}
 |\Delta\alpha|\le c_\alpha+M_\alpha|\Delta\beta_c|,\qquad
 |\Delta\beta_c|\le c_\beta+M_\beta|\Delta\beta_c|.
\end{equation}
If $Z=I-M_\beta$ is invertible with entrywise nonnegative inverse, then
\begin{equation}
 r_\beta=Z^{-1}c_\beta,\qquad r_\alpha=c_\alpha+M_\alpha r_\beta
\end{equation}
give radii about $\widehat\theta$ enclosing all feasible physical coefficient vectors. A positive contraction witness $w=Z^{-1}\mathbf1>0$, $M_\beta w=w-\mathbf1$, can be checked explicitly. These are inclusion bounds, not first-order error expansions.

Linear extraction encloses $T,H$. Interval determinant and adjugate arithmetic encloses
\begin{equation}
 q=\det\mathcal W(T),\qquad
 h=\tr\!\left[T\T H^{-1}\mathcal S\!\left(\adj(\mathcal W(T))\,\operatorname{coord}(TH-HT\T)\right)\right],
\end{equation}
where $\mathcal S$ turns skew coordinates into a matrix. Divide by $\det H$ only when its interval excludes zero. Polynomial Lagrange maps enclose $q(0)$ from $q(t)-q_dt^d$ and $h(0)$ from $h(t)$. Return an entropy interval only if the $q(0)$ interval is positive; otherwise report certification failure. This remains valid with rational cancellation or zero $h$.

The general construction is analytical; only its $n=2$ specialization was implemented in the retained experiment. For $K=\left(\begin{smallmatrix}2&1/3\\-1/2&3\end{smallmatrix}\right)$, $D=\diag(1,2)$ and $B=\diag(1,3)$ at offset $t=1$, exact baseline entropy is $49/360$. A wider $28$-query grid with $u\in\{0,1,2,4,8,16,32\}$ and $v\in\{0,1,9,49\}$, using alternating admissible synthetic relative errors $10^{-8}$, certifies
\begin{equation}
 [0.12776465563369143719,\ 0.14501136074833214903].
\end{equation}
A separate admissible error pattern also certifies an enclosing interval. The narrower inherited grid fails at $10^{-8}$, and the wider grid fails at $10^{-6}$ and $10^{-4}$. All sixteen scalar-ball and twenty componentwise cases, including failures, are retained in the evidence. Failure is not proof that the observations are uninformative or that this precision is necessary. The input spectral errors are not acquired from finite records, and no confidence level or record-length claim follows.

\section{Formal scope and retained numerical failures}\label{app:verification}
The formal inventory is explicitly separated from physical bridge assumptions.
\begin{itemize}
\item \textbf{Inherited twenty declarations.} Finite matrix-power walks, observation determinant structure, diagonal-load invariance, nonzero/inverse criteria and the repaired chain's actual edges. These files were unchanged and not recompiled in the new extension.
\item \textbf{GridIdentity, three new theorems.} Successive root counts for an actual nested polynomial, including the $(4n-1)\times2n$ grid, and rational cross identity with queried denominators explicitly nonzero. The physical OU representation and degree bounds remain external.
\item \textbf{EndpointReturn, five new theorems.} Degree drop with equal top coefficients; polynomial determination with the shared leading coefficient; full-class and commuting-class endpoint return; and zero numerator. Nonzero $q(0)$ is explicit. No entropy or stability premise is proved here.
\item \textbf{QueryCounts, five new theorems and three definitions.} Nonroot counts for a supplied nonzero bounded-degree polynomial, grid cardinality, the exact three- and four-state example counts, and a conditional expected-budget implication. Probability, pattern success and the exact data-rank certificate are not formalized.
\item \textbf{CongruenceBridge, four new theorems.} Actual real finite-matrix congruence preserves skewness, intertwines the supplied Lyapunov actions, has the supplied left inverse, and is injective. The determinant equality on the restricted skew space and data recovery of the intertwiner remain external.
\item \textbf{RegressionControls, three new theorems.} Counterexamples to undersized-grid uniqueness, zero-denominator cross multiplication and separate unreduced numerator/denominator identification from cancelled ratios. Three additional expected-failure modules reject deliberately false claims.
\end{itemize}
The new extension used Lean 4.35.0, with five proof modules, one independent reimport/axiom-audit module and three expected-failure modules. Its clean accepted rebuild is distinct from earlier failed and exploratory attempts, which remain recorded. The accepted axiom union is $\{\texttt{propext},\texttt{Classical.choice},\texttt{Quot.sound}\}$. No claim is made that all forty inherited-plus-new statements were newly compiled or that their count proves any full physical theorem.

Finite computations have narrower purposes. The exact dark-pair and weak-link identities, repeated-pole realization, cancelled entropy curve, noncommuting-diffusion control and final query counts corroborate algebraic steps. In a $24$-case double-precision Gram test with moments synthesized from physical matrices, one five-state Cholesky factorization failed and the largest reported normalized entropy error was about $0.04697$; condition estimates reached $4.85\times10^{17}$. Repeating those cases and five additional full-diffusion cases at $100$ decimal digits completed all $29$ reconstructions, with maximum absolute discrepancy below $4.73\times10^{-87}$. The extra precision supports the algebraic calculation, not experimentally available precision.

The continuous receiver evidence includes finite projections, independent covariance calculations and innovation-filter diagnostics. Continuous-AWGN information/estimation identities are established~\cite{weissman_2010}. Some double-precision comparisons exhibited data-processing discrepancies near $10^{-17}$; principal cases were rechecked at $65$ digits with the expected ordering. The very small chain diagnostic and ODE absolute errors are not interval certified. The analytical bound does not rely on those numerical values. Original failed parsers, solver diagnostics and unsuccessful certificate cases remain part of the provenance rather than being removed from the reported controls.

The present manuscript contains no new trajectory estimator or experiment. Its figures are deterministic explanatory diagrams and high-precision evaluations of an existing lower-bound formula. The accompanying evidence map binds each principal claim to its retained source and distinguishes theorem proofs, finite checks, accepted formal statements and unresolved operational questions.

\clearpage
\urlstyle{same}
\setlength{\bibsep}{2pt}
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}